\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{105962}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Jannik Wappler},pdftitle={Simultaneous elliptic Wieferich lattices:
 a regulator obstruction and conductor dependence for rank-two curves}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\Sha}{\mathrm{Sha}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\HH}{\mathsf H}
\newcommand{\DD}{\mathsf D}
\title{\bfseries\LARGE Simultaneous elliptic Wieferich lattices\\[4pt]
\Large A regulator obstruction and conductor dependence\\ for rank-two curves}
\author{Jannik Wappler}
\date{Version 2, 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For an elliptic curve over $\Q$ and a good prime $p\ge5$, we ask when
every rational point is locally divisible by $p$. At nonanomalous primes
this means that the first elliptic Wieferich digit vanishes on the whole
Mordell--Weil group. We give an explicit necessary lower bound for the
real regulator in every positive rank. The argument combines the index
of the reduction kernel with a lower height bound at the required
formal depth. At anomalous primes the depth depends on local $p$-torsion.
In three conductor bands containing 112,460 eligible rank-two curves
from Cremona's tables, the frequency at $5$ rises from $0.71\%$ to
$1.17\%$ to $1.46\%$. We relate vanishing to the first denominator divisible by $p$ in
an elliptic divisibility sequence. In rank one the deficit at low
height disappears at large denominator size. In rank two the relevant
restriction concerns the two successive minima of the reduction
kernel. On two fresh panels at five, restricting both good
square-root denominators to be at least $5^4$ gives joint rates of
$3.97\%$ and $3.33\%$ against a $4\%$ benchmark. The tests at five
and seven have limited power. The results support a size explanation
for part of the conductor gradient.
\end{abstract}

\section{The question at a fixed prime}

Fix a good prime $p\ge5$ of an elliptic curve $E/\Q$. Write $m=\#E(\F_p)$
and let $E_i\subset E(\Q_p)$ denote the formal subgroup at depth $i$.
For $p\nmid m$ and $P\in E(\Q)$ the digit
\[
             \lambda_p(P)=p^{-1}\log_E([m]P)\pmod p
\]
is an additive function with values in $\F_p$. The factor $m^{-1}$\enspace sometimes included in this definition has no effect on its zeros.
We study the event that the digit vanishes identically.
More generally, including primes dividing $m$, our event is
\begin{equation}\label{ev}
   \operatorname{loc}_p:E(\Q)/pE(\Q)\longrightarrow E(\Q_p)/pE(\Q_p)
   \quad\text{is the zero map}.
\end{equation}
We call this zero localization. In the nonanomalous rank-two data we
also call it a joint zero. A uniform random linear functional on a
space of dimension $r$ vanishes with probability $p^{-r}$. This gives
a benchmark. The arithmetic distribution in a conductor band is a
separate question.

The key observation is that if \eqref{ev} holds at a nonanomalous prime,
\emph{every} element of the rational reduction kernel has depth at least
two. Even its shortest nonzero point must then have an $x$-denominator
divisible by $p^4$. Theorem~\ref{main} compares the cost in real height
with the space available in the lattice. This argument also distinguishes
two ways a curve can be excluded. A small regulator can rule out the
required minimum without evaluating any logarithm. Finding one point
of insufficient depth directly detects a local failure.

\subsection*{Precedents and scope}

Voloch \cite{voloch} distinguishes multiplication by the group order
from multiplication by the reduction order of an individual point.
His account of Silverman's work \cite{silverman} concerns a fixed point
and varying primes, including a conditional non-Wieferich result for
special curves. We use Silverman here through Voloch's account.

Katz \cite[\S\S4,7, Conjecture 7.4]{katz} already considers the tuple of
Wieferich fractions of a free basis of a fixed geometrically non-CM
elliptic curve of rank at least two as the good prime varies.
His $x/y$ parameter reverses our sign. The relevant tuple consists
of the individual digits. Applying the group-order construction to
$E^r$ instead would multiply each digit by $m^{r-1}$.
We apply the perturbation argument of \cite[\S5, p.~6]{katz}
to illustrate a limitation of equidistribution. Replacing each zero tuple by
$(1/p,0,\ldots,0)$ moves it by $1/p$, which preserves equidistribution
and removes all exact joint zeros. Equidistribution alone supplies no
first-digit frequency law of the precision required here.

Dogra \cite[\S4]{dogra} studies Wieferich statistics in connection
with local division and linear forms in logarithms. Ray and Sujatha
\cite[\S4.3]{ray} study the image in the free local direction and
discuss a rank-one frequency heuristic. A November 2026 project
note \cite[\S6, ETP6]{sieve} explicitly identifies joint vanishing on
a particular rank-two curve with increased depth and deduces density
zero conditional on equidistribution. These are precedents for the
observable itself.

Wuthrich \cite[\S\S1--2]{wuthrich} studies the minimum of the square
root of the canonical height in the depth lattice and uses geometry
of numbers. Siksek \cite[\S3]{siksek} uses the height determinant and
index in descent. Related explicit height estimates appear in
\cite{cs,cps}. We use these established ideas to give a fixed-prime
inequality with a computable height loss and to measure its reach
across curves. We make no priority claim for the simultaneous condition,
the lattice method or the height comparison techniques.

\section{Reduction, depth and the regulator}

Use a global minimal integral equation and its parameter $u=-x/y$ at
the origin. Set
\[
 A=E(\Q_p),\quad F=E(\F_p),\quad e=\gcd(m,p),\quad n=m/e,\quad
 T=E(\Q)_{\rm tors},\quad t=\#T.
\]
Write $B_i=E(\Q)\cap E_i$ for $i\ge1$, where $E_i$ consists of the
points in the formal group with $u\in p^i\Z_p$. Let $r$ be the rational
rank. Hasse's bound $|m-(p+1)|\le 2\sqrt p$ gives
$m\le p+1+2\sqrt p<p^2$ for $p\ge5$. Thus $n$ is prime to $p$,
even when $p=5$ and $m=10$. We call $e=p$ anomalous and distinguish split and nonsplit
according as $A[p]$ is nonzero or zero.

Smooth reduction gives $A/E_1=F$. The formal logarithm for the minimal
differential identifies $E_i$\enspace isometrically with $p^i\Z_p$. Indeed
its linear term is $u$ and the coefficient of degree $j$ has valuation
at least $-v_p(j)$ by integration. For $j\ge2$ the nonlinear term
gains at least $j-1-v_p(j)>0$ on differences in $p\Z_p$.
The inverse follows by contraction on each ball.
In particular $\log_E(u)\equiv u\bmod p^2$ on $p\Z_p$.
Thus $pE_1=E_2$ and torsion injects into $F$.

\begin{lemma}[Local depth]\label{depth}
Define the required depth $k$ by
\[
\begin{array}{lccc}
\toprule
 &p\nmid m &p\mid m,\ A[p]\ne0 &p\mid m,\ A[p]=0\\
\midrule
 k&2&2&1\\
\bottomrule
\end{array}
\]
For $P\in A$ one has $P\in pA$ exactly when $[n]P\in E_k$.
Consequently \eqref{ev} is equivalent to
$\red E(\Q)\subseteq pF$ and $B_1=B_k$. It fails if $p\mid t$.
Otherwise one can test it on a full-rank set of free index prime to $p$.
\end{lemma}
\begin{proof}
The subgroup $pF$ is the prime-to-$p$ part of $F$, of order $n$.
Thus $[n]P$ reduces to zero precisely when $\red P\in pF$.
The homomorphism
\[
 F[p]\longrightarrow E_1/E_2,\qquad \bar Y\longmapsto [p]Y\bmod E_2
\]
is well defined for any lift $Y$. Its image is $(pA\cap E_1)/E_2$.
Its kernel is the reduction of $A[p]$, since if $[p]Y\in pE_1$
we may subtract an element of $E_1$ to obtain a torsion lift.
Thus $pA\cap E_1=E_k$ in all three cases. Multiplication by $n$
is invertible on $A/pA$ and preserves formal depth. Applying the
pointwise result to $B_1$ and then to $[n]P$ for rational $P$ proves
the group criterion. A nonzero rational point of order $p$ cannot
have a local $p$-division point of order $p^2$, since $p^2\nmid m$.
For $p\nmid t$ the stated generators span modulo $p$.
\end{proof}

Define the full $x$-height and regulator by
\[
 q(P)=\lim_{j\to\infty}4^{-j}h_x([2^j]P),\qquad
 R=\det(\langle P_i,P_j\rangle)_{i,j=1}^r,
\]
where $h_x$ is the absolute logarithmic height of $x$,
$\langle P,Q\rangle=(q(P+Q)-q(P)-q(Q))/2$, and the $P_i$ are
a free basis modulo torsion. Let $\gamma_r$ denote Hermite's constant
for squared length divided by covolume to the power $2/r$.

\begin{theorem}[Regulator obstruction]\label{main}
Suppose $r\ge1$ and $p\ge5$ is good. Put
$d=\#\red E(\Q)/t$. Let $L_k$ be any lower bound for $q$ on
$B_k\setminus\{O\}$, for instance \eqref{lower} below.
If \eqref{ev} holds, then $d\mid n/t$ and
\begin{equation}\label{reg}
 R\ \ge\ \frac{1}{d^2}\left(\frac{\max(0,L_k)}{\gamma_r}\right)^r
 \ \ge\ \frac{t^2}{n^2}\left(\frac{\max(0,L_k)}{\gamma_r}\right)^r .
\end{equation}
\end{theorem}
\begin{proof}
Projection to the free lattice embeds $B_1$ because $T\cap E_1=0$.
Its image has index $[E(\Q):B_1+T]=d$. Under \eqref{ev} the
reduction image lies in $pF$, giving the divisibility. The projected
lattice has covolume $d\sqrt R$ in the height metric. Hermite's
inequality gives a nonzero vector of squared length at most
$\gamma_r(d^2R)^{1/r}$. Its lift belongs to $B_1=B_k$ and has
the same height. Rearrangement gives \eqref{reg}.
\end{proof}

The determinant on any independent full-rank set is $R$ times the
square of its index, so a violation even with this larger determinant
suffices. In rank zero, \eqref{ev} holds exactly for $p\nmid t$ and
there is no minimum to bound. Exact Hermite constants are known in
dimensions $1$ through $8$ and $24$ \cite{martinet,ck}.
We use $\gamma_2=2/\sqrt3$ and $\gamma_3=2^{1/3}$.
In other ranks one may substitute any proven upper bound. For example
$\gamma_r\le r$ follows by applying Minkowski's theorem to a cube of
half-side just above the $r$-th root of the covolume.

\subsection{An explicit lower bound}

Write $x=X/Z$ with coprime integers and $Z>0$. For an integer $c\ge1$
put $H_c(X,Z)=\max(|X|,c|Z|)$. With the usual Weierstrass invariants
the homogeneous duplication polynomials are
\begin{align*}
 F_4&=X^4-b_4X^2Z^2-2b_6XZ^3-b_8Z^4,\\
 G_4&=4X^3Z+b_2X^2Z^2+2b_4XZ^3+b_6Z^4.
\end{align*}
Let $B$ be the largest square dividing $|\Delta_E|$. Choose a positive
rational lower bound
\[
  \rho\ \le\ \Phi(X,Z)=
  \frac{\max(|F_4(X,Z)|,c|G_4(X,Z)|)}{H_c(X,Z)^4}
  \qquad ((X:Z)\in\mathbf P^1(\mathbf R)).
\]
Such a bound exists by compactness, since duplication on the $x$-line
has degree four and the two forms have no common projective zero.

\begin{lemma}\label{height}
A valid choice in Theorem~\ref{main} is
\begin{equation}\label{lower}
                 L_k=\log(cp^{2k})+\tfrac13\log(\rho/B).
\end{equation}
\end{lemma}
\begin{proof}
First $g(P)=\gcd(F_4(X,Z),G_4(X,Z))$ divides $B$. At any prime
$\ell\mid Z$, $F_4$ is a unit. Otherwise $x$ and hence $y$ are
$\ell$-integral. Translate $P$ to $(0,0)$ by subtracting its two
coordinates. The translated equation has $\ell$-integral coefficients
$a'_i$ and $a'_6=0$. The affine duplication denominator
$(2y+a_1x+a_3)^2$ is unchanged by translation.
The numerator changes by subtracting $x$ times that denominator.
Thus up to units the common valuation is that of $(-b'_8,b'_6)$, where
\[
 b'_6=(a'_3)^2,\qquad
 b'_8=a'_2(a'_3)^2-a'_1a'_3a'_4-(a'_4)^2 .
\]
Put $w=\min(v_\ell(a'_3),v_\ell(a'_4))$. When $v_\ell(a'_4)$ is
strictly smaller, its square dominates in $b'_8$. Otherwise $b'_6$
has valuation $2w$. Thus $v_\ell(g)=2w$.
Since $b'_4=2a'_4+a'_1a'_3$ has valuation at least $w$, the formula
\[
 \Delta_E=-(b'_2)^2b'_8-8(b'_4)^3-27(b'_6)^2+9b'_2b'_4b'_6
\]
gives $v_\ell(\Delta_E)\ge2w$, including at $2$ and $3$.

Now take $O\ne P\in B_k$. All its doubles have infinite order.
In reduced coordinates,
\[
 \log H_c(2P)=4\log H_c(P)+\log\Phi(P)-\log g(P).
\]
The two heights $\log H_c$ and $h_x$ differ by at most $\log c$.
Iterating and summing the weights $4^{-j-1}$ for $j\ge0$ yields
$q(P)\ge\log H_c(P)+\frac13\log(\rho/B)$.
The expansion $x=u^{-2}(1+O(u))$ has integral coefficients in the
parenthesis, so $p^{2k}\mid Z$. This gives \eqref{lower}.
\end{proof}

On the four charts $(X,Z)=(\pm cz,1),(c,\pm z)$ with $0\le z\le1$
the denominator of $\Phi$ is $c^4$.
A polynomial lies between its Bernstein coefficients on the interval,
since the basis is nonnegative and sums to one. Subdivide at rational
midpoints until on each piece one numerator polynomial has coefficients
of one sign bounded away from zero. This terminates since the coefficients
on shrinking intervals approach the function values uniformly and the
maximum is bounded below. The minimum of the rational bounds works.
With a fixed subdivision budget one can abstain if no positive bound
was obtained.

\subsection{Selmer and BSD consequences}

\begin{corollary}\label{sel}
Assume $\Sha(E/\Q)[p]=0$ and $r\ge1$. The kernel at $p$ on
$\Sel_p(E/\Q)$ has dimension $r+\dim_{\F_p} E(\Q)[p]$ precisely
when \eqref{ev} holds. Full dimension for the finite fine group
implies \eqref{reg}. For the $p$-primary fine group, if $A[p]=0$,
dimension $r$ of its $p$-torsion likewise implies \eqref{reg}.
\end{corollary}
\begin{proof}
Kummer identifies the ordinary $p$-Selmer group with $E(\Q)/p$
under the stated assumption, and the local Kummer maps are injective.
This gives the first assertion.

Take a finite set $S$ containing $p$, infinity and all bad primes.
By the finite fine group we mean the kernel of all restrictions at
$S$ on $H^1(G_S,E[p])$, where $G_S$ is the Galois group unramified
outside $S$. At good $\ell\ne p$ the local Kummer image is unramified
since division lifts over an unramified extension by good reduction and
\'etaleness. Its order is $\#E(\F_\ell)[p]$ since multiplication by $p$
is invertible on the formal kernel. This equals the order of the
unramified group $E[p]/(\mathrm{Frob}_\ell-1)E[p]$ by rank-nullity.
Thus the fine group is the simultaneous kernel on $\Sel_p$.
Full dimension forces \eqref{ev}. For the converse one needs vanishing
at the other places too, automatic for example if $E(\Q_\ell)[p]=0$
at finite $\ell\in S$ away from $p$. An open pro-$\ell$ subgroup
admits division by $p$, and the quotient is finite. The real condition
is automatic for odd $p$.

For the $p$-primary fine group of \cite[Definition 2.1]{ray},
$\Sha[p]=0$ implies $\Sha[p^\infty]=0$. Passing to direct limits,
the ordinary Selmer group is $E(\Q)\otimes\Q_p/\Z_p$.
Outside $S$ the unramified Kummer argument applies at every $p^a$,
hence also in the limit. The local tensors at finite places away
from $p$ vanish by the open-subgroup argument and divisibility of
$\Q_p/\Z_p$. At the real place multiplication by $p$ is surjective.
At $p$ only the free direction of the completion survives, since
$E_1\simeq\Z_p$ has finite index. Thus the fine group is the kernel
of a map $(\Q_p/\Z_p)^r\to\Q_p/\Z_p$. On $p$-torsion this is
reduction modulo $p$ of localization followed by free projection.
Zero localization implies dimension $r$ of this kernel on $p$-torsion.
When $A[p]=0$ the converse follows as well. In the split anomalous
case the projection discards local torsion.
\end{proof}

\begin{corollary}[Conditional on BSD]
Assume the rank and leading-coefficient assertions of BSD, using
$\Omega_E=\int_{E(\mathbf R)}|\omega_E|$ for a minimal differential,
$C_E$ the product of finite Tamagawa numbers and the above height
convention. For positive rank, \eqref{ev} implies
\[
 \frac{L^{(r)}(E,1)}{r!}
 =\frac{\Omega_E C_E\abs{\Sha(E/\Q)}}{t^2}R
 \ \ge\ \frac{\Omega_E C_E\abs{\Sha(E/\Q)}}{n^2}
       \left(\frac{\max(0,L_k)}{\gamma_r}\right)^r .
\]
\end{corollary}
\begin{proof}
Substitute the second bound of \eqref{reg} in the assumed equality.
\end{proof}

\section{The common valuation and the two Wieferich conditions}

Assume $r\ge1$. For a basis $Q_1,\ldots,Q_r$ of $B_1$ put
$s=\min_i v_p(\log_E Q_i)$ and $z_i=p^{-s}\log_E Q_i$.
The minimum is finite, intrinsic and at least one, since the logarithm
is injective there and a change of basis is integral in both directions.
For every $j\ge1$,
\begin{equation}\label{index}
 B_j=\left\{\sum a_iQ_i:\ \sum a_iz_i\equiv0
       \pmod {p^{\max(j-s,0)}}\right\},\qquad
 [B_1:B_j]=p^{\max(j-s,0)} .
\end{equation}
Indeed, additivity gives the congruence, and one $z_i$\enspace is a unit, so
the linear form maps onto the residue group.

This gives a qualification to the paragraph after the opening formula
of Wuthrich \cite[\S7, p.~8]{wuthrich}. The displayed formula with
unnormalized logarithms is correct. The subsequent assertion that at
least one basis logarithm has valuation one fails exactly when
$B_1=B_2$, hence exactly at joint zero for $p\nmid m$. There is also
a shift of one level. Even if $s=1$, using the logarithms divided by
$p$ with modulus $p^j$ gives $B_{j+1}$. Wuthrich's Proposition~5
\cite[\S2]{wuthrich} remains valid. The index divisibility in \S1
suffices for its upper bound.

In rank two, Wuthrich's lattice-type conjecture
\cite[Conjecture~1 and Proposition~18]{wuthrich} predicts that the
logarithm of the shortest nonzero length in $B_j$ differs from
$\tfrac{j}{2}\log p$ by a bounded amount for fixed $E$ and $p$.
Here length means $\sqrt{q(P)}$. The projective direction loses the
common valuation, and shifting $j$ by a fixed amount preserves this
growth law. Thus the conjecture alone does not determine the
proportion with $s\ge2$ across curves.

\paragraph{An example at 5.}
On Cremona \texttt{12696h1}, $y^2=x^3-x^2+8x+316$, take
$P=(10,36)$, $Q=(1,18)$. The catalogue gives rank two and trivial
torsion. Here $m=9$. At auxiliary primes $13,17$ the orders are
$15,20$. After multiplication by the respective order divided by $5$,
the coordinates in the cyclic subgroups of order five, taking the
first nonzero image as generator, are $(0,1)$ and $(1,3)$. Their
independence certifies index prime to $5$. Exact addition gives
\[
            u([9]P)\equiv50,\qquad u([9]Q)\equiv100\pmod{125}.
\]
Thus $9\langle P,Q\rangle$ has index prime to $5$ in $B_1$ and both
displayed points have depth two. It follows that $s=2$.

\paragraph{Anomalous primes.}
For a point with reduction order $o(P)$, call the tests $[m]P\in E_2$
and $[o(P)]P\in E_2$ ordinary and strong, respectively, following
\cite{voloch}. The adjective ordinary describes the test regardless of
reduction type. The simultaneous strong condition is $B_1=B_2$.
Apply the test to $B_1$, and conversely use $[o(P)]P\in B_1$.
For $p\nmid m$ both tests agree with local divisibility pointwise.
At an anomalous prime apply the connecting map of Lemma~\ref{depth}
to $\red([n]P)$. In the nonsplit case it is injective, so the ordinary
test is exactly local divisibility. In the split case the ordinary
test is automatic, while \eqref{ev} requires both the reduction and
depth conditions.

In the standard order $[a_1,a_2,a_3,a_4,a_6]$, \texttt{200838l1}
has model $[1,0,1,434,2516]$. At $7$ both $P=(-2,41)$ and $Q=(79,689)$
reduce to order $7=m$. Their $[7]$-multiples have parameters $49,294$
modulo $343$, so both points pass the strong test. Yet
$P+2Q=(823/196,-189545/2744)$ has reduction order one and depth one.
Testing the strong condition on these two points misses the failure
in their span.

On \texttt{204723t1}, with model $[1,-1,0,563286,233706257]$, again
$m=7$ at $7$. The lift $(0,36)$ modulo $49$ has parameter $21$
modulo $49$ after multiplication by $7$, so the connecting map is
nonzero. This calculation can be done over $\Q$ by replacing $a_6$
by $36^2$, which leaves the smooth equation unchanged modulo $49$.
The two catalogue generators have $x$-coordinates $-36797/196$
and $72928/49$, both of depth one. The torsion is trivial. Thus
\eqref{ev} holds although $B_1\ne B_2$.

\subsection{Denominators and a basis test}\label{denoms}

For a nontorsion point $P$ let $r_P$ be the order of its reduction.
Write $x([a]P)=A_a(P)/B_a(P)^2$ in lowest terms with $B_a(P)>0$.
This denominator sequence is the elliptic divisibility sequence used
here. To distinguish an integer from the subgroup $B_i$, we also
write $D(W)$ for the positive square-root denominator of $x(W)$.
Thus $B_a(P)=D([a]P)$.

\begin{lemma}\label{eds}
At any good prime $p\ge5$, for the group-order digit defined by the
formula in the introduction, one has
\[
  \lambda_p(P)=0
  \quad\Longleftrightarrow\quad
  v_p(B_{r_P}(P))+v_p(m/r_P)\ge2 .
\]
If $p\nmid m$, joint vanishing on generators modulo $p$ is equivalent
to each of
\[
 B_1=B_2,\qquad
 p^2\mid D(W)\ \text{for all } W\in B_1\setminus\{O\},\qquad
 p^2\mid D(W)\ \text{on an integral basis of } B_1.
\]
\end{lemma}
\begin{proof}
The first positive index with $p\mid B_a(P)$ is $r_P$, since this is
the first multiple reducing to the origin. On $E_1$ the expansion
$x=u^{-2}(1+O(u))$ and the logarithmic isometry give
$v_p(D(W))=v_p(\log_E W)$ for rational $W\ne O$. Multiplication of
$[r_P]P$ by $m/r_P$ adds exactly $v_p(m/r_P)$ to this valuation.
This proves the first assertion, including the anomalous case where
the digit tests the ordinary condition.

Now let $m$ be a unit at $p$. On $B_1$ the kernel of $\lambda_p$
is precisely $B_2$. The group $B_1$ is free of full rank, so
additivity reduces vanishing there to a basis test. Conversely
$[m]R\in B_1$ for every rational $R$ and
$\lambda_p([m]R)=m\lambda_p(R)$. Hence vanishing on $B_1$ suffices.
\end{proof}

For the rest of the size analysis assume $p\nmid m$. Let $D^g(W)$
be the factor of $D(W)$ supported on primes of good reduction and put
\[
 S(W)=\log D^g(W),\qquad
 b(W)=\left\lfloor S(W)/\log p\right\rfloor,\qquad
 S_{r_P}=S([r_P]P).
\]
There is an elementary observation behind the first bin. For nonzero
$W\in B_1$, $p$ divides $D^g(W)$. If $S(W)<2\log p$, this integer
is smaller than $p^2$, so the digit cannot vanish. In particular
$S_{r_P}<2\log p$ forces $\lambda_p(P)\ne0$. Exact denominator sizes
determine the outcome and therefore cannot serve as explanatory
covariates. We use integer comparisons with powers of $p$ for all
bin boundaries.

\subsection{When a mixed direction matters}\label{lines}
Fix a marking $P,Q$ of the free rank-two group and consider a
distribution of such marked curves at the same prime. Write $t_L$
for the zero probability on a coefficient line $L$ in
$\mathbf P^1(\F_p)$, $J$ for the joint probability, and
$\delta_L=1/p-t_L$. A nonzero functional kills one line and a zero
functional kills all $p+1$. Thus $\sum_L t_L=1+pJ$. Substitution gives
\[
 \operatorname{Cov}(\mathbf1_{\lambda_p(P)=0},
                     \mathbf1_{\lambda_p(Q)=0})
 =J-t_Pt_Q=-\frac1p\sum_{L\ne P,Q}\delta_L-\delta_P\delta_Q ,
\]
where $P,Q$ in a subscript denote the two axes. For example, if
the axes have nonnegative deficits and the mixed deficits have
positive sum, the covariance is negative.

On the subpopulation with $\bar P=\epsilon\bar Q$ of order greater
than two, the sign $\epsilon=\pm1$ is unique. Put
$U=P-\epsilon Q$ and $V=P+\epsilon Q$. Then $U\in B_1$ whereas
$\bar V=2\bar P\ne O$. Their determinant $2\epsilon$ is a unit.
Within each sign stratum $t_V-t_U=\delta_U-\delta_V$.
Suppose within geometrically specified strata one short line loses
probability $d\in[0,1/p]$ and the others keep rate $1/p$.
Averaging, each deficit is the mean loss assigned to that line.
Any nonzero mean loss on mixed lines gives negative covariance.
More loss on $U$ than on $V$ gives the observed ordering.
These are distributional hypotheses. Uniform independent digits
satisfy the same group identities with neither effect. Indeed every
line has a kernel representative by multiplication by $m$, and the
relation defining $U$ alone does not make it shortest.

\section{Rank two at five}

\subsection{Frames and census}

Three earlier samples motivated the conductor comparison. At $5$,
among 350 admitted rank-two models apiece, there were 3 joint zeros
in a catalogue sample with $50000\le N<70000$, 17 in the family
\[
 y^2=x^3+(u^2-v^2-1)x+v^2,\qquad (0,v),\ (1,u)\in E(\Q),
\]
and 9 in a sample of short models with integer coefficients of absolute
value at most 256. All three required good nonanomalous reduction and
$5$-saturated points. The different selection rules and conductor
ranges preclude attributing the differences to any one variable.

We therefore fixed the source and used every rank-two curve of good
nonanomalous reduction at $5$ in three half-open bands of Cremona's
tables \cite{cremona}. Rank and coverage are taken from the catalogue.
For inference we used only curve number one in each isogeny class.
We separated conductors previously used in the experiments, then
reserved conductors by hashing the conductor with a fixed prefix
and taking residues $0$ through $3$ modulo ten. All curves at a
conductor share their assignment. The release gives the rule and
the prior-use list. The census includes those earlier conductors.
A further panel uses number-one curves with $200000\le N<300000$,
excluding prior use, with the same local eligibility.

\begin{table}[htbp]\centering
\caption{Joint zeros at $5$. Entries are hits over eligible curves.
Only representatives enter the two rightmost columns.}\label{census}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$N$ in thousands & All curves & Rate & Training & Reserved\\
\midrule
$[10,50)$   & $80/11\,228$ & $0.713\%$ & $40/5\,442$ & $32/3\,748$\\
$[100,200)$ & $389/33\,132$ & $1.174\%$ & $230/16\,504$ & $126/10\,810$\\
$[300,500)$ & $997/68\,100$ & $1.464\%$ & $541/33\,880$ & $339/22\,489$\\
\midrule
Total & $1\,466/112\,460$ & & $811/55\,826$ & $497/37\,047$\\
\bottomrule
\end{tabular}
\end{table}

The rise in Table~\ref{census} occurs in both subsets. For band
score $b_i=0,1,2$ and outcome $y_i$, put
$U_N=\sum_{i:N_i=N}(b_i-\bar b)(y_i-\bar y)$, centering within
the sample being tested. The prespecified ordered statistic
$\sum_N U_N/(\sum_N U_N^2)^{1/2}$ is $5.284$ on training conductors
and $4.081$ on reserved conductors. The corresponding one-sided normal
tails are $6.31\cdot10^{-8}$ and $2.25\cdot10^{-5}$. This reference
calculation allows dependence within conductors and treats conductors
as independent clusters. The finite counts themselves require no
sampling model. The ordering across these bands does not establish
monotonicity at individual conductors or an asymptotic law.

\subsection{Two different exclusions}

Write $\HH$ for failure of the weaker, $t/n$ version of
\eqref{reg}, using the numerical determinant of the supplied points.
The cutoff is a theorem. Its application here uses floating-point
regulators and logarithms, checked by separate computations, without
interval enclosures. The polynomial bounds use integer arithmetic with at most nine
bisection levels.
A zero lower estimate gives no exclusion.

Write $\DD$ for a direct local calculation. Among nonzero coefficient
vectors in $[-4,4]^r$ whose combination $W$ reduces to $O$, take one
of least numerical height in the box, identifying opposite signs.
For the tested ranks and primes, Hasse's bound gives
$m\le p+1+2\sqrt p<5^r$. Two combinations in $\{0,\ldots,4\}^r$ have equal reduction.
Flag the row if $W\notin E_k$, computed from its reduced denominator.
This tests part of the outcome directly. No global minimum assertion
is needed.

\begin{table}[htbp]\centering
\caption{Two screens at $5$. The column \emph{Both} gives the number of rows
excluded by both screens. \emph{Left} gives the number excluded by neither. All hits survive both tests.}\label{five}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Panel & Rows & Hits & $\HH$ & $\DD$ & Both & Union & Left\\
\midrule
Training & 55\,826 & 811 & 2\,453 & 51\,398 & 2\,449 & 51\,402 & 4\,424\\
Reserved low & 3\,748 & 32 & 650 & 3\,562 & 648 & 3\,564 & 184\\
Reserved middle & 10\,810 & 126 & 522 & 10\,021 & 522 & 10\,021 & 789\\
Reserved high & 22\,489 & 339 & 507 & 20\,501 & 506 & 20\,502 & 1\,987\\
Reserved total & 37\,047 & 497 & 1\,679 & 34\,084 & 1\,676 & 34\,087 & 2\,960\\
Further band & 28\,022 & 383 & 919 & 25\,831 & 915 & 25\,835 & 2\,187\\
\bottomrule
\end{tabular}
\end{table}

A preliminary calculation reported 22,118 exclusions among the
37,047 reserved representatives, giving $497/14\,929\simeq3.329\%$
among the remainder. This figure arose from a pointwise test using
the reduced height of $4W$ and two duplication gcds. To see its
meaning, let $\sigma$ be an upper bound for $\Phi$ and put
$g=g(W)$, $h=g(2W)$. The test flagged a failure of
\[
 H_c(4W)^3\,\sigma\,g^{12}h^3B
       \ \ge\ (cp^{2k})^{48}\rho^{16}.
\]
Indeed, if $W\in E_k$, two duplications alone give
$H_c(4W)g^4h\ge (cp^{2k})^{16}\rho^5$.
Cube this and use $\sigma B\ge\rho$. Thus every such failure
already shows $W\notin E_k$, independently of the regulator.
The historical count was checked to be contained in $\DD$.
We retire that filter. Table~\ref{five} separates the counts. Only three reserved rows fail $\HH$ without failing $\DD$.
The rate after $\HH$ alone is $497/35\,368$.
Conditioning on a successful local digit of $W$ instead changes
the question, so the unconditional $1/25$ benchmark cannot simply
be reused on the union survivors.

\subsection{A marked-lattice model}

The original prediction exercise fixed its covariates and predictions
before the further band's outcomes were opened, but selected rows
using the retired filter. We refit the original model separately on
each revised selection. All revised comparisons are retrospective.
Only the training split supplies fitting outcomes.

Let $D$ be the height determinant, $G=\sqrt{q(P_1)q(P_2)}$ and
$w=q(W)$. We retain the covariate
\[
 a=\left[w-\log(625c)-\tfrac13\log\rho+
           \tfrac14\log g+\tfrac1{16}\log h+\tfrac1{48}\log B\right]_{0}^{3},
\]
where the brackets clip to $[0,3]$. If the lower estimate is zero
set $a=3$ and the missing-bound indicator $I=1$, otherwise $I=0$.
This continuous height feature uses the first two finite losses.
It imposes no pointwise exclusion. The logistic regression uses
\[
 X=(1,\log(D/G),\log G,\log w,\log(m/t),a,a^2,I,\mathbf1_{m=6}).
\]
The basis, reduction kernel and local data form part of the input.
The model is therefore sensitive to more than the abstract height
lattice.

For fitted probabilities $\pi_i$ from maximum likelihood, compute a
two-sided normal reference test of the pooled difference
$\sum(y_i-\pi_i)$ on each evaluation set. Its estimated variance is
\[
 \sum_N\left(\sum_{i:N_i=N}(y_i-\pi_i)\right)^2+
             d_*^\mathsf{T} V d_*,
 \qquad d_*=\sum_i \pi_i(1-\pi_i) X_i^\mathsf{T}.
\]
Here $V=H^{-1}(\sum_N S_NS_N^\mathsf{T})H^{-1}$ uses the training
information $H=\sum_i\pi_i(1-\pi_i)X_i^\mathsf{T}X_i$
and training scores $S_N=\sum_{i:N_i=N}X_i^\mathsf{T}(y_i-\pi_i)$.
This delta-method calculation uses disjoint training and evaluation
conductors. It does not account for post-selection of the revised
analysis.

\begin{table}[htbp]\centering
\caption{Retrospective refits on survivors. Each cell group reports
sample size, observed and predicted counts, and the pooled $P$-value.}
\label{fit}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
&\multicolumn{4}{c}{Reserved}&\multicolumn{4}{c}{Further band}\\
\cmidrule(lr){2-5}\cmidrule(l){6-9}
Exclude & Rows & Obs. & Pred. & $P$ & Rows & Obs. & Pred. & $P$\\
\midrule
$\HH$ & 35\,368 & 497 & 538.10 & .152 & 27\,103 & 383 & 413.55 & .200\\
$\DD$ & 2\,963 & 497 & 540.85 & .098 & 2\,191 & 383 & 401.15 & .403\\
$\HH\cup\DD$ & 2\,960 & 497 & 540.93 & .098 & 2\,187 & 383 & 401.07 & .405\\
\bottomrule
\end{tabular}
\end{table}

Pooled agreement is a weak diagnostic. With $\HH$ alone the three
lowest fitted-risk fifths in the further band have \emph{no} hits
against $38.57$ predicted in total. The upper two have $166$ and
$217$ against $97.89$ and $277.10$. Thus the absence of a significant
pooled discrepancy in Table~\ref{fit} conceals substantial local
miscalibration. A general frequency model remains open.

\section{Other primes and rank three}

We used the further band at $7$ and $11$ in ranks two and three,
including all good reduction types. A separately specified supplement
extended rank three to number-one curves outside this band below
$500000$, including earlier conductors there. The primary panel
excluded prior-use conductors, so the combined counts do not claim
complete coverage below that limit. Each row is a curve--prime pair.

\begin{table}[htbp]\centering
\caption{Validation at $7$ and $11$. The last two lines give combined
rank-three totals. No hit failed either screen.}\label{other}
\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Panel & $p$ & $r$ & Rows & Hits & $\HH$ & $\DD$ & Both & Left\\
\midrule
Primary &7&2&41\,351&325&3\,184&35\,856&1\,804&4\,115\\
Primary &11&2&48\,286&184&2\,636&44\,312&1\,546&2\,884\\
Primary &7&3&1\,638&0&778&1\,622&771&9\\
Primary &11&3&1\,747&0&909&1\,736&900&2\\
Supplement &7&3&5\,829&0&2\,600&5\,754&2\,562&37\\
Supplement &11&3&6\,195&0&3\,046&6\,121&2\,989&17\\
\midrule
Combined &7&3&7\,467&0&3\,378&7\,376&3\,333&46\\
Combined &11&3&7\,942&0&3\,955&7\,857&3\,889&19\\
\bottomrule
\end{tabular}
\end{table}

At rank two, 324 of the 325 hits at $7$ and all 184 at $11$ were
nonanomalous. The remaining hit is \texttt{204723t1} above. No split
anomalous row gave zero localization. The rank-three comparison has
no positive instance, so the implication is tested vacuously there.

Multiplying the rank-three totals by $p^{-3}$ gives $21.77$ and
$5.97$ expected hits. Restricting to the nonanomalous rows, where
the single-functional benchmark applies, gives \mbox{$7374/343\simeq21.50$}
and \mbox{$7856/1331\simeq5.90$} to two decimals. The theorem supplies a partial
explanation. Its numerical screen excludes 3,316 and 3,883 of those
nonanomalous rows. The direct depth test leaves only 15 and 6
nonanomalous possibilities, respectively, all of which pass the
regulator screen. This second reduction uses actual local information.
The theorem alone does not force the observed zeros or determine a
probability on the remaining rows.

\subsection*{Computational checks}

The catalogue calculations used two checks of saturation, PARI/GP
saturation and reduction characters. For a good auxiliary prime
$\ell$ with $p$ dividing $\#E(\F_\ell)$ exactly once, multiply
reductions by $\#E(\F_\ell)/p$ and take coordinates in the order-$p$
subgroup. Independent rows modulo $p$ certify full free rank modulo
$p$ when $p\nmid t$, as on the panels here. The rank inputs remain
catalogue assumptions. The supplied height determinants were compared
with PARI height matrices.

Formal logarithms in PARI and exact rational multiplication gave the
same local outcomes. In the latter calculation depth is half the
$p$-valuation of the reduced $x$-denominator, including depth zero.
For anomalous rows we compared a lift modulo $p^2$ with a division
polynomial calculation. The counts were recomputed from separate
implementations of the group law and the fitted results checked
using independent likelihood solvers. A separate numerical sanity
check of the height estimate used 16,092 point--weight evaluations,
including repetitions, without a violation. It used a numerical
minimum. The justification for \eqref{lower} is Lemma~\ref{height}.

\section{Height and denominator size}\label{sizes}

\subsection{Rank one}
First consider the marked catalogue generator in rank one. We split
Cremona curves of number one below conductor $500000$ by conductor
hash, testing good nonanomalous reduction separately at each prime.
Here and below $q$ is the full canonical $x$-height. The validation
sample gives the following extremes of the height distribution.
Some previously examined controls recur here. Removing conductors
of earlier rank-one controls preserves the pattern.

\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$ & $q(P)<2$ & \% & $q(P)\ge16$ & \% & $100/p$\\
\midrule
5 & 2071/12522 & 16.54 & 415/2117 & 19.60 & 20.00\\
7 & 2015/16928 & 11.90 & 384/2599 & 14.77 & 14.29\\
11 & 1782/21934 & 8.12 & 288/3286 & 8.76 & 9.09\\
\bottomrule
\end{tabular}
\end{center}

A more direct comparison uses $S_{r_P}$. For a fresh catalogue
sample at five we took $50000\le N<100000$, removed prior observations
and specified overlap risks, and retained the first eligible curve
label of number one per conductor and rank. A conductor hash separated
the primary sample from a reserve. Table~\ref{onebin} gives all
individual size bins up to the recorded cap. The large-size criterion
was fixed at $S_{r_P}\ge4\log 5$. The primary sample gives
$999/4923=20.29\%$ and the descriptive replication gives
$492/2529=19.45\%$. The deficit seen at low height is absent at
this resolution. The primary one-sided test for a deficit gives
$P=0.703$. This comparison does not establish exact uniformity.

\begin{table}[htbp]
\centering\small
\caption{Rank one at five. Each entry counts vanishing digits over
eligible points. The percentages use the indicated bin alone.}\label{onebin}
\begin{tabular}{rrrrrrr}
\toprule
$b$ & Primary & \% & Reserve & \% & Combined & \%\\
\midrule
1 & 0/1430 & 0.00 & 0/731 & 0.00 & 0/2161 & 0.00 \\
2 & 194/670 & 28.96 & 92/340 & 27.06 & 286/1010 & 28.32 \\
3 & 106/485 & 21.86 & 60/233 & 25.75 & 166/718 & 23.12 \\
4 & 67/333 & 20.12 & 31/210 & 14.76 & 98/543 & 18.05 \\
5 & 63/314 & 20.06 & 36/156 & 23.08 & 99/470 & 21.06 \\
6 & 53/253 & 20.95 & 17/130 & 13.08 & 70/383 & 18.28 \\
7 & 59/271 & 21.77 & 25/110 & 22.73 & 84/381 & 22.05 \\
8+ & 757/3752 & 20.18 & 383/1923 & 19.92 & 1140/5675 & 20.09 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why two marked generators can miss the obstruction}
In the same catalogue design require $b([r_P]P),b([r_Q]Q)\ge4$
for the two supplied generators. Joint vanishing occurs on
$15/1484$ primary and $11/786$ reserve curves. With the observed
margins, independence would give $48.93$ and $31.53$ respectively.
In the signed collisions of \S\ref{lines}, the counts of $U$-only
and $V$-only zeros are $8$ versus $43$ among $235$ primary curves,
and $2$ versus $15$ among $131$ reserve curves. The mixed-direction
comparison was chosen after seeing the primary results. The catalogue
study's public record establishes the order of publication but cannot
establish the order of computation on the public generators. We use
these rank-two results only as supporting evidence.

The distinction is intrinsic. For example, replace $P,Q$ by
$P+aQ,P+(a+1)Q$. This is a unimodular change, preserving the kernel
and the joint event. For any fixed denominator bound, points below
that bound on the good part of the denominator are integral outside
a fixed finite set of primes. By Siegel's theorem there are finitely
many such points. The multiples by the respective reduction orders
escape that finite set as $a$ tends to infinity, since the orders
divide $m$. Both marked sizes can therefore grow while a short
kernel relation remains unchanged.

\subsection{The conductor gradient revisited}
On the earlier rank-two census at five, compute the two squared
successive minima in the supplied lattice, allowing reduction modulo
the image of rational torsion. This lattice suffices for testing
vanishing by saturation at five. Its minima may differ from those
of the full lattice. In the ordered score of Table~\ref{census},
centering both the band score and the outcome over the full census
gives $6.86$. Centering within pairs of height bins gives $0.95$.
For each squared minimum the positive cut points were
$1/2,1,2,4,8,16,32,64$, with equality assigned to the upper bin.
The calculation retains conductor clustering. This retrospective
comparison suggests that the distribution of short vectors changes
across bands. It cannot identify a causal effect.

\section{A preregistered test on the full reduction kernel}\label{newtest}

\subsection{Selection and certification}
We fixed the selection, tests and decision rule before the generator
search, using the Stein--Watkins tables \cite{sw}. We chose the first
eligible model in file order per composite conductor
$10^6\le N<1.5\cdot10^6$, with a prime factor exceeding $500$,
listed rank two, trivial torsion and good nonanomalous reduction
at both five and seven. We excluded earlier conductors, including
those reconstructed from the earlier parametric families. A separate
audit checked the exclusion lists and found no intersecting conductor.
The input tables supplied models without the generators needed to
measure the outcomes. Hashing the conductor assigned disjoint panels
A and B. Both primes use the same curves.

Of $21\,911$ candidates, $1\,837$ failed a height certificate or
exceeded the prescribed search limit before measurement. This selection
can change the height distribution. We retained $9\,902$ curves in A
and $10\,172$ in B. Rank upper bounds rely on PARI's two-descent.
The two arithmetic checks share that input. We required a full
Mordell--Weil basis, since saturation only at the tested prime can
leave the successive minima incorrect.

Here is the index check. The duplication bounds and a finite search
over rational $x$ certify $q(R)>1/4$ for every nonzero point and
$q(P),q(Q)<20$ for the candidate generators. The full covolume is
then greater than $\sqrt3/8$ by plane lattice reduction. The pair
spans area less than $20$, so its index is less than $160/\sqrt3$.
In addition to saturation in PARI, a separate check used height
bounds and reductions at auxiliary primes. For each possible prime
divisor $\ell$ of the index, it ruled out divisibility by $\ell$
on every coefficient line modulo $\ell$. Indeed if the index were
divisible by $\ell$, the pair would be dependent modulo $\ell$ in
the full group.

Set $d_0=\ord(\bar P)$ and let $j$ be the least positive integer
with $j\bar Q\in\langle\bar P\rangle$. Choose $0\le i<d_0$ with
$i\bar P+j\bar Q=0$. Eliminating the second coordinate and then
the first gives the kernel basis $(d_0,0),(i,j)$. Gauss reduction
in the height pairing gives $W_1,W_2$. Independent interval bounds
certified in every retained case
\[
 0<q(W_1)<q(W_2)<\min\{q(W_1+W_2),q(W_1-W_2)\}.
\]
In particular $2|\langle W_1,W_2\rangle|<q(W_1)$. No translate of
$W_2$ along $W_1$ shortens it. For an absolute second coefficient
at least two the orthogonal projection alone has squared length
greater than $3q(W_2)$. This certifies both successive minima up to
sign. PARI logarithms and independent rational arithmetic agreed on
the vanishing indicators.

\subsection{The large-size comparison}
The primary restriction is $\min_i b(W_i)\ge4$. The order by height
need not agree with the order by denominator. We used the binomial
reference $1/p^2$ for independent conductors with a common conditional
probability, doubled the smaller inclusive tail (capped at one),
and applied Bonferroni correction across the four comparisons.
Table~\ref{large} reports power against halving the reference rate
at the observed sample size, with family level $0.05$.

\begin{table}[htbp]
\centering\small
\caption{Joint zeros on fresh conductors. The last four columns refer
to curves with both minima large. The reference rates are $4\%$ and
$100/49\%\simeq2.04\%$.}\label{large}
\begin{tabular}{rcrrrrrr}
\toprule
$p$ & Panel & All & Both large & Rate (\%) & Raw $P$ & Adj.\ $P$ & Power\\
\midrule
5 & A & 235/9902 & 21/529 & 3.97 & 1 & 1 & .510\\
5 & B & 204/10172 & 18/541 & 3.33 & .5021 & 1 & .481\\
7 & A & 125/9902 & 28/887 & 3.16 & .0348 & .1394 & .448\\
7 & B & 135/10172 & 24/894 & 2.68 & .2198 & .8793 & .439\\
\bottomrule
\end{tabular}
\end{table}

The restricted rate exceeds the overall rate in every row.
All four comparisons are compatible with $1/p^2$ after correction.
The limited power leaves room for substantial differences. At seven
both point estimates exceed the reference, with a nominal signal
only in A. An excess remains a hypothesis for new data.

\subsection{What the individual bins show}
Table~\ref{fine} separates the bins after observing the outcomes.
It pools panels only for description. The directional columns count
each minimum in its own bin. The joint columns count each curve once,
in the smaller of its two denominator bins. The data release also
gives the ordered bin pairs by panel. No test in Table~\ref{large}
was chosen from these finer comparisons.

\begin{table}[htbp]
\centering\small\setlength{\tabcolsep}{4pt}
\caption{Individual size bins in the kernel. Directional rates count
zeros among vectors, joint rates among curves. The final row includes
all bins from eleven onward.}\label{fine}
\begin{tabular}{rrrrrrrrr}
\toprule
& \multicolumn{4}{c}{$p=5$}&\multicolumn{4}{c}{$p=7$}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
$b$ & Direction & \% & Joint & \% & Direction & \% & Joint & \%\\
\midrule
1 & 0/17574 & 0.00 & 0/13948 & 0.00 & 0/15811 & 0.00 & 0/12965 & 0.00 \\
2 & 2920/8096 & 36.07 & 326/3743 & 8.71 & 1865/6959 & 26.80 & 160/3709 & 4.31 \\
3 & 1102/4541 & 24.27 & 74/1313 & 5.64 & 686/4478 & 15.32 & 48/1619 & 2.96 \\
4 & 515/2659 & 19.37 & 20/522 & 3.83 & 449/3040 & 14.77 & 18/778 & 2.31 \\
5 & 377/1859 & 20.28 & 8/268 & 2.99 & 332/2250 & 14.76 & 13/449 & 2.90 \\
6 & 260/1254 & 20.73 & 7/128 & 5.47 & 247/1580 & 15.63 & 7/217 & 3.23 \\
7 & 181/903 & 20.04 & 1/64 & 1.56 & 183/1178 & 15.53 & 6/144 & 4.17 \\
8 & 121/672 & 18.01 & 2/37 & 5.41 & 121/895 & 13.52 & 4/70 & 5.71 \\
9 & 102/514 & 19.84 & 0/24 & 0.00 & 73/654 & 11.16 & 0/38 & 0.00 \\
10 & 91/412 & 22.09 & 0/13 & 0.00 & 66/543 & 12.15 & 2/26 & 7.69 \\
11+ & 344/1664 & 20.67 & 1/14 & 7.14 & 403/2760 & 14.60 & 2/59 & 3.39 \\
\bottomrule
\end{tabular}
\end{table}

At five the first bin forces failure, but the next two directional
rates are $36.07\%$ and $24.27\%$. Even at a fixed bin, transferring
the rank-one rate can be misleading. For instance the corresponding
second bin in Table~\ref{onebin} gives $28.32\%$.
A separate preregistered comparison multiplied two rank-one rates
frozen at five, distinguishing only whether each vector passed the
threshold. For a rate $k/n$ at five, the transferred probability
$4k/((p-1)(n-k)+4k)$ preserves the odds relative to the reference
odds $1/(p-1)$. The product underpredicted
joint counts in both panels at both primes when neither vector passed,
even after correction over twelve calibration tests. A retrospective
decomposition by individual bin indicates that much of this error
comes from changes in bin composition and in the marginal rates.
Multiplying two rates also assumes conditional independence.
The size explanation therefore receives partial support.

\section{Interpretation and open questions}
A possible explanation for the conductor gradient is that smaller
conductors favour lower heights. Shorter kernel vectors then tend
to have smaller good denominators. Indeed the height estimate above
gives $2S(W)\le q(W)-\log c+\tfrac13\log(B/\rho)$ when $\rho>0$,
since $H_c(W)\ge cD(W)^2$. The loss varies with the curve.
Small denominators can leave too little room for a second factor
of $p$. One failure prevents joint vanishing. The census scores and
restricted rates support this heuristic. The second bin already
exceeds the benchmark, so the observed rates do not rise monotonically.

Can one predict the mixture of the first few bins and the joint rate
within each pair from the height form and reduction data? Do the
excesses at seven persist on an independently selected sample with
adequate power? In rank three the same basis test applies, but the
absence of a positive example in the present data leaves both the
relevant conductor scale and the role of the third minimum open.

\paragraph{Data availability.}
\href{https://github.com/bsd-data/wieferich-lattices/tree/v2.0}{Release \texttt{v2.0}}
contains data and replay scripts. The SHA-256 digest of \texttt{SHA256SUMS} is
\begin{center}\small\ttfamily
5ad78fedbe17e8b1e0d44d6b82b139b5678814ece4d8d257c7018446aa68bbcb
\end{center}

\paragraph{Acknowledgements.}
I thank John Cremona for making the elliptic curve tables available.
I used OpenAI Codex, Claude Code and Grok Build for mathematical exploration,
proof drafting, computation and preparation of the text. Separate
AI-assisted audits and independent implementations checked the
arguments and numerical results. These checks do not constitute
formal proof verification or independent human peer review.

\small\raggedright


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{ck} H. Cohn and A. Kumar,
Optimality and uniqueness of the Leech lattice among lattices,
\emph{Ann. of Math.} \textbf{170} (2009), 1003--1050.
\bibitem{cremona} J. E. Cremona, Elliptic curve data,
\url{https://github.com/JohnCremona/ecdata}. The data release specifies
the snapshot used.
\bibitem{cps} J. E. Cremona, M. Prickett and S. Siksek,
Height difference bounds for elliptic curves over number fields,
\emph{J. Number Theory} \textbf{116} (2006), 42--68.
\bibitem{cs} J. E. Cremona and S. Siksek,
Computing a lower bound for the canonical height on elliptic curves
over $\Q$, \S\S2--3, especially Proposition 1, author manuscript.
\bibitem{dogra} N. Dogra, The Chabauty--Coleman method and $p$-adic
linear forms in logarithms, \href{https://arxiv.org/abs/2008.09560v1}{arXiv:2008.09560v1}.
\bibitem{katz} N. M. Katz, Wieferich past and future,
in \emph{Topics in Finite Fields}, Contemp. Math. \textbf{632}
(2015), 253--270.
\href{https://web.math.princeton.edu/~nmk/wieferich38.pdf}{Author version},
\S5, p.~6 and Conjecture 7.4, pp.~8--9.
The author text does not print the publication year. The publication
details follow the bibliographies of Dogra \cite{dogra} and
R. Li and J. Zhao, \href{https://arxiv.org/abs/2601.12753v1}{arXiv:2601.12753v1}.
\bibitem{martinet} J. Martinet, \emph{Perfect Lattices in Euclidean
Spaces}, Springer, 2003.
\bibitem{ray} A. Ray and R. Sujatha, Arithmetic statistics for the fine
Selmer group in Iwasawa theory,
\href{https://arxiv.org/abs/2112.13335v2}{arXiv:2112.13335v2}.
\bibitem{siksek} S. Siksek, Infinite descent on elliptic curves,
\emph{Rocky Mountain J. Math.} \textbf{25} (1995), 1501--1538.
\bibitem{silverman} J. H. Silverman, Wieferich's criterion and the
$abc$-conjecture, \emph{J. Number Theory} \textbf{30} (1988), 226--237.
Cited indirectly via \cite{voloch}.
\bibitem{voloch} J. F. Voloch, Elliptic Wieferich primes,
\emph{J. Number Theory} \textbf{81} (2000), 205--209.
\bibitem{sieve} Roy van Rijn, \emph{A triangular prime sieve in the
actual rational closure}, \S6, Proposition ETP6, project note,
17 November 2026. \url{https://github.com/royvanrijn/jacobian-research}.
\bibitem{wuthrich} C. Wuthrich, \emph{On $p$-adic elliptic logarithms
and $p$-adic approximation lattices}, manuscript, 26 April 2006.
\bibitem{sw} W. A. Stein and M. Watkins, A database of elliptic
curves---first report, in \emph{Algorithmic Number Theory},
Lecture Notes in Computer Science \textbf{2369} (2002), 267--275.
\end{thebibliography}
\end{document}